\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={When depth changes the cost of data},
pdfsubject={Time, score feedback and storage before model selection}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{\mathsf T}

\newcommand{\B}{\mathbb B}

\newcommand{\row}{\mathrm{row}}
\newcommand{\en}{\mathrm{ent}}
\newcommand{\ud}{\mathrm{d}}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\Gam}{\Gamma}
\newcommand{\bits}{\mathcal B}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries When depth changes the cost of data\par}
\vspace{.48em}
{\large Time, score feedback and storage before model selection\par}
\vspace{.55em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
A data set of $n$ observations in fixed dimension is discarded before choosing an interacting network. We ask how many bits must survive to answer every later empirical mean and first parameter differential. In a residual softmax model with at most $L$ steps, elapsed time $T$ and total absolute score coefficients at most $\lambda\le1$ per step, the controlling quantity is
$\Gamma=L\log(1+(T+\lambda T^3)/L)$.
For a common quantizer applied separately to each observation the sharp precision is $\Theta(\Gamma+\log(1/\eps))$ bits. An arbitrary joint message needs the full order of that cost times $n$ whenever $\Gamma\ge C\log n$. At fixed accuracy it needs only $n^{o(1)}$ bits for $\Gamma=o(\log n)$. With sufficiently many steps the time threshold for full scores is of order $(\log n)^{1/3}$, whereas uniform averaging has threshold of order $\log n$. The lower bound uses value queries alone, one real input coordinate and four hidden coordinates. It exploits feedback near a balanced attention distribution. An interval calculation exhibits two 17-point data sets identical after binary64 input rounding whose exact outputs differ by more than seven for one common reader.
\end{abstract}

\section{The information in a long computation}

Suppose that a collection of real observations expires before the analyst has chosen a model. A summary should allow the analyst to try many models, compute their empirical objectives and decide which parameters to train. A simple option is to round each observation finely enough that the largest possible error in the final answer stays small. A second option is to encode the observations jointly. An unordered set can have far fewer distinguishable responses than the list of all its rounded points might suggest.

For a fixed-dimensional residual attention family these two options can have very different costs. With bounded weights and bounded total residual time, a bounded number of bits suffices at fixed error, however many observations are supplied. As the computation becomes longer the situation changes. Even when each observation is a single real number, a joint message can require as many bits, up to constants, as retaining every observation at its worst-case required precision.

The surprising scale is the time at which this occurs. Under fine time discretization a local instability with constant gain per unit time can accumulate a log sensitivity proportional to time. A softmax head can do more. Allocate part of the elapsed time to separating two groups of keys and values. At zero query, attention on the two groups is balanced. A small query displacement changes the weights in proportion to the key separation. Converting the weight displacement back into a value multiplies it by the value separation. Each separation can grow linearly in time. The resulting rate of amplification can grow quadratically, leading to a cubic dependence of log sensitivity on elapsed time.

A single large derivative would be insufficient to establish the cost of retaining a data set. It could correspond to just one unstable aggregate, recoverable by sending that aggregate to high precision. We show that a reader can focus the instability on any one of many independently movable observations and pass its effect through an empirical mean. All keys are generated by the same observations. Their changes have to be controlled, even when the reader is tuned to one specific point.

Earlier work addresses high-dimensional inputs at fixed time \cite{unmasked}, fixed-dimensional inputs at fixed time \cite{stable} and ordered causal streams \cite{causal}. Here dimension is fixed, the law is unordered and the time and score budgets vary together. We also ask what changes when only the score channels saturate or when the values saturate as well.

\section{A model chosen after storage}

Inputs lie in the unit ball $X=\B_r^d\subset\R^d$ with fixed $d\ge1$ and $1\le r\le\infty$. Write $\mu=n^{-1}\sum_{i=1}^n\delta_{x_i}$, allowing repetitions. For a finite probability law $\nu$ on $X$ let $z_0(x)=Ax+b$ and use any finite width. In one step, suppressing the step index on the matrices, define
\begin{align}
 S(x,y)&=z(x)^\T Pz(y),\qquad
 H_\nu(x)=\frac{\int e^{S(x,y)}Dz(y)\,\ud\nu(y)}
                   {\int e^{S(x,y)}\,\ud\nu(y)},\label{eq:head}\\
 z_{j+1}(x)&=z_j(x)+h_j\tanh(Bz_j(x)+CH_\nu(x)+b_j).\label{eq:step}
\end{align}
Here $z=z_j$ and $\tanh$ acts coordinatewise. The field depends on the law throughout the computation. For any number of steps $l\le L$ the read is
\begin{equation}\label{eq:J}
                   J_\nu=\int a^\T z_l(x)\,\ud\nu(x).
\end{equation}

Fix $1\le s\le\infty$ and $B_*\ge1$. Write $\nm{M}_{\row,q}=\max_i\nm{M_{i,:}}_q$ and $\nm P_{\en}=\sum_{i,j}|P_{ij}|$. Our variable budgets are $T\ge1$, $L\ge8$ an integer and $0\le\lambda\le1$. At initialization and at every step assume
\begin{align}
 &\nm A_{\row,s},\quad\nm b_\infty,\quad\nm a_1,\quad
 \nm B_{\row,1},\quad\nm C_{\row,1},\quad\nm D_{\row,1},\quad
 \nm{b_j}_\infty\le B_*,\nonumber\\
 &\nm P_{\en}\le\lambda,\qquad h_j\ge0,\qquad \sum_{j<l}h_j\le T .
 \label{eq:budget}
\end{align}
Matrices can change with the layer. The common step convention $h_j=T/L$ is a special case. At $\lambda=0$ every head is a uniform average. Local nonlinearities and repeated communication through these averages remain available.

The norm $\nm{\xi}_*$ of a parameter direction is the maximum of all the parameter block norms displayed in \eqref{eq:budget}. The step sizes are fixed for differentiation. The score perturbation is allowed entry norm one even at a model with $P=0$. We test ambient derivatives. Repeating the same direction at tied occurrences covers training a shared weight.

The encoder is given the observations and public budgets including $n$, without the model. The decoder must answer $J_\mu$ and $\ud J_\mu[\xi]$ for every permitted model and $\nm\xi_*\le1$ within additive error $\eps$. A randomized procedure must succeed simultaneously with probability at least $2/3$ on each input. Write $\bits$ for the least worst-case retained bits. There is no charge for temporary workspace, the analyst's model or the time to decode. All subsequent queries can depend on the message. In a second problem the encoder applies just one map $Q:X\to\{0,1\}^b$ separately to every point, allowing an arbitrary joint decoder from the codewords. Write $b_{\rm row}$ for the least such $b$. For each fixed random tape the same map is applied at every occurrence. The map cannot depend on the other observations, their positions or fresh randomness at repeated occurrences.

\section{Main results}

Put
\begin{equation}\label{eq:scale}
 m=1+\log(1/\eps),\qquad
 \Gam=L\log\!\left(1+\frac{T+\lambda T^3}{L}\right),\qquad
 D_*=m+\Gam .
\end{equation}
Logs are natural. Positive constants $c,C$ below can depend on $d,r,s,B_*$ and can change between bounds. They are independent of $n,T,L,\lambda,\eps$. We consider $n\ge2$ and $0<\eps\le\eps_0$ for a sufficiently small constant $\eps_0$.

\begin{theorem}[Precision and joint storage]\label{t:main}
For the model above,
\begin{align}
 b_{\rm row}&=\Theta(D_*),\label{eq:precision}\\
 cD_*\min\{n,m^d+e^{c\Gam}\}
   \ \le\ &\bits\ \le\
 CD_*\min\{n,m^d e^{C\Gam}\}.\label{eq:sandwich}
\end{align}
The upper bounds use deterministic encodings and a single decoded probability law for the entire model family. The lower bounds require only values, and hold even restricting the computation to $L$ equal steps. The part of the joint lower bound proportional to $D_*\min\{n,e^{c\Gam}\}$ uses only a single real input coordinate and width at most four.
\end{theorem}

\begin{corollary}[Transition at fixed small error]\label{c:transition}
If $\Gam\ge C\log(2n)$, then $\bits=\Theta(nD_*)$ at every stated accuracy. At fixed small accuracy, $\Gam=o(\log n)$ gives $\bits=n^{o(1)}$, and $\Gam\le c\log n$ gives $\bits=o(n)$ for a sufficiently small $c$. With $\lambda=1$ and $L\ge T^3$, the transition in $T$ is therefore of order $(\log n)^{1/3}$. For $\lambda=0$ and $L\ge T$, it is of order $\log n$.
\end{corollary}

\begin{proof}
Apply \eqref{eq:sandwich}, using $\log(1+x)\asymp x$ for $0\le x\le2$ in the last two regimes.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Regime & Order of $\Gam$ & Time at $\Gam\asymp\log n$\\
\midrule
$L\ge T^3$, $\lambda=1$ & $T^3$ & $(\log n)^{1/3}$\\
$L=T$, $\lambda=1$ & $T\log(1+T)$ & $\log n/\log\log n$\\
$L\ge T$, $\lambda\le T^{-2}$ & $T$ & $\log n$\\
\bottomrule
\end{tabular}
\end{center}

For instance, take $T=\sqrt{\log n}$ and $L=\lceil T^3\rceil$ at fixed small accuracy. Allowing $\lambda=1$ requires $\Theta(n(\log n)^{3/2})$ bits. Setting $\lambda=0$ allows $n^{o(1)}$ bits even though the derivative query still includes score perturbations. The distinction is possible without learned positional encodings or dimension growth.

\smallhead{What is sharp.}
Equation~\eqref{eq:sandwich} gives the full rate for bounded time and again above the large-$\Gam$ threshold. Uniformly it gives
\[
 \log(1+\bits/D_*)=\Theta\!\left(\min\{\log(2n),\,\Gam+d\log m\}\right)
\]
since the maximum of two nonnegative numbers and their sum agree up to a factor of two. The exponential constants in \eqref{eq:sandwich} are different. The lower packings supply the larger of a spatial and a time-dependent term. Combining them multiplicatively would require keeping independently addressable observations stable under the same interacting keys. We do not determine a leading threshold constant or a matching bit count at all intermediate times. Full raw precision cost refers to the order $nD_*$ for the stated empirical task. It is not a claim about lossless storage of arbitrary real inputs.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[->] (0,0)--(11.1,0) node[below] {$\log n$};
\draw[->] (0,0)--(0,3.6) node[above] {$T$};
\draw[thick,navy,domain=1:8,samples=60] plot (\x,{.39*pow(\x,.333333)});
\draw[thick,pine,domain=1:8,samples=60] plot (\x,{.39*sqrt(\x)});
\draw[thick,clay,domain=1:8] plot (\x,{.39*\x});
\node[right,navy] at (8,.65) {Linear keys and values};
\node[right,pine] at (8,1.24) {Saturated scores};
\node[right,clay] at (8,3.12) {Both saturated};
\end{tikzpicture}
\caption{Orders of the transition times at fixed small error, $\lambda=1$ and $L\ge T^3$. For each model, well below its scale joint memory is $n^{o(1)}$. Above a sufficiently large multiple it is of order $nD_*$ with the corresponding $D_*$. The constants and the exact crossover are unresolved. See Theorem~\ref{thm:saturation} for the two saturated variants.}
\end{figure}

\section{Prior work}

\smallhead{Data summaries and later choices.}
Karnin and Liberty \cite{karnin} study discrepancy-based sketches and coresets. Tukan et al.\ \cite{tukan} explicitly seek a common data subset across a neural family. Attention coresets \cite{liberty} address future reads on given keys and values. Questions about depth and KV cache capacity also arise in multistep reasoning. Wang \cite{wang} studies pointer chasing with a locality-respecting controller and specified dimensions and precision. Here the encoder may produce an arbitrary bit string subject to the storage budget. The query fixes even the first projection after storage, and the output is an interacting empirical objective. Our reader can use arbitrarily precise real arithmetic. The bits in the theorem describe what must pass from the original data to that reader.

\smallhead{Three companion results.}
The unmasked model in \cite{unmasked} permits post-storage choice of a bounded residual attention network. It gives high-dimensional bounds and shows how a tied update can amplify a selected small coordinate in time of order $\log d$. In fixed dimension, \cite{stable} establishes the rate $m\min(n,m^d)$ for fixed positive duration, by analyticity and an odd-moment packing. We give the short packing argument in Section~\ref{sec:ridge} to isolate this inherited term. The causal result \cite{causal} studies ordered histories, positions and continuations at bounded duration. Here we study unordered inputs at varying duration. Constants depending arbitrarily on time, or an obstruction based on selecting one of many input coordinates, would not give the result.

\smallhead{Regularity and dynamics.}
Kim, Papamakarios and Mnih \cite{kim}, Castin, Ablin and Peyr\'e \cite{castin}, and Emadi \cite{emadi} study Lipschitz bounds and sensitivity of attention. In particular the importance of a balanced attention split for sensitivity and the use of tokenwise norms are already understood. Furuya et al.\ \cite{furuya} address Lipschitz transformer approximation. Kawata and Suzuki \cite{kawata} treat attention as a map on measures. Stability of shared recurrent computations \cite{miller} and time discretization in residual networks \cite{sander} are established themes. Hahn and Rofin \cite{hahn} study sensitivity on the Boolean cube, while Sanford, Hsu and Telgarsky \cite{sanford} relate transformer depth to parallel computation. Universal approximation, sensitivity to changing a bit and the ability to distinguish a long list of independent real inputs ask different questions.

\smallhead{Score scaling.}
Chen et al.\ \cite{chen}, Bruno et al.\ \cite{bruno}, and Hayase and Karakida \cite{hayase} study changes in attention as the score scale and context length vary. The threshold here concerns retained information over many residual interactions. At the balance point used in our scalar amplifier, every attention weight is exactly uniform. Growth arises from the response to small changes of these weights. The skip and local updates are part of the construction, so results about rank collapse of pure attention \cite{dong} do not apply directly.

\section{Upper bounds with explicit time dependence}\label{sec:upper}

Two observations matter for controlling long computations. First, one must compare \emph{normalized} heads when changing a state. Bounding a numerator and an inverse denominator separately at every layer can lose a factor exponential in the logit size at every step. Second, a larger factor can be paid once for changing the input law, since the moment integrals can be recorded to additional precision.

Write $U=c_0(1+T)$, with $c_0$ chosen sufficiently large in terms of $d,B_*$. On the cube $Q=[-1,1]^d$ every real state has maximum norm at most $U/2$. This follows at initialization from the row bound and at updates from $\abs{\tanh}\le1$. Thus all real logits have magnitude at most $\lambda U^2$. Put
\[
                 A_*=1+\lambda U^2 .
\]
By concavity and the step budget, for any fixed constant $C$,
\begin{equation}\label{eq:product}
 \prod_j(1+Ch_j A_*)\le (1+CT A_*/L)^L\le e^{C'\Gam}.
\end{equation}
Here we pad by zero steps. Also $\Gam\ge\log(1+T)$ by the binomial inequality. Every fixed power of $U$ can thus be absorbed in $e^{C'\Gam}$.

\subsection{A normalized comparison}

For any finite vector of real logits $s_i$ and positive probability masses $\pi_i$, set $w_i=\pi_i e^{s_i}/\sum_j\pi_j e^{s_j}$. If each logit changes by a complex number $\delta_i$ with $|\delta_i|\le 1/10$, then
\[
   \widetilde w_i=\frac{w_i e^{\delta_i}}{\sum_j w_j e^{\delta_j}},
   \qquad
   \sum_i|\widetilde w_i|\le2,\qquad
   \sum_i|\widetilde w_i-w_i|\le C\max_i|\delta_i|.
\]
Indeed the common scaled denominator differs from one by at most $e^{1/10}-1$. For a differentiable family of such weights, direct differentiation gives
\begin{equation}\label{eq:normal}
 \dot{\widetilde w}_i=\widetilde w_i
       \left(\dot{\widetilde s}_i-\sum_j\widetilde w_j\dot{\widetilde s}_j\right),
 \qquad \sum_i|\dot{\widetilde w}_i|\le6\max_i|\dot{\widetilde s}_i| .
\end{equation}
These estimates are uniform in the number of atoms. In all complex extensions the transposes in \eqref{eq:head} remain algebraic transposes.

\begin{lemma}[A common complex radius]\label{l:complex}
For a large enough constant $a>0$ put $\rho=e^{-a\Gam}$. For any allowed model and any finite probability law on $X$, all fields are jointly holomorphic in the hypothetical input $x$ and parameter increment $v$ on a neighborhood of
\[
 \{x:\operatorname{dist}_\infty(x,Q)\le\rho\}\ \times\
                 \{v:\nm v_*\le\rho\}.
\]
The states have maximum norm at most $U$. The perturbed logits are within $1/10$ of their real counterparts and the preactivations have imaginary parts of modulus at most $\pi/4$. On this set the head denominators have modulus at least $\tfrac12 e^{-\lambda U^2}$.
\end{lemma}

\begin{proof}
Compare a complex evaluation to the original real computation at a point in $Q$ within $\rho$ of the complex input. Let $e_j$ be the largest state difference over all such pairs, components and permissible increments. This includes all real source points paired with themselves. Initially $e_0\le C\rho$. When the states have maximum norm at most $U$, each logit displacement is at most
\[
            C(\lambda U e_j+U^2\rho).
\]
The two terms come from changing the states at fixed $P$ and changing $P$ itself. As long as this is below $1/10$, normalized comparison bounds the displacement of the context by
\[
          C\big(e_j+U\rho+U(\lambda U e_j+U^2\rho)\big)
            \le C(A_*e_j+U^3\rho).
\]
The preactivation has the same displacement bound. Whenever it is small enough, the segment from the real to the perturbed preactivation stays within $|\operatorname{Im}z|\le\pi/4$. On that strip $|\tanh'(z)|\le 2$ by the formula for $|\cosh z|^2$. Hence
\[
             e_{j+1}\le(1+Ch_j A_*)e_j+Ch_j U^3\rho.
\]
Equation~\eqref{eq:product} gives $e_j\le C(1+T U^3)e^{C'\Gam}\rho$. Choose $a$ so large that this bound satisfies all the preceding smallness requirements with slack at every layer. This closes the induction. The scaled denominator estimate at the start of this section gives the stated absolute lower bound. All operations are now holomorphic on a neighborhood by finite composition.
\end{proof}

The lemma also applies when the outer input is real and the source argument of an integrand is complex. Both arguments use fields from the same law. In particular, with fixed parameters in the allowed complex ball, every scalar component of
\begin{equation}\label{eq:tests}
    e^{S(x,y)},\qquad e^{S(x,y)}D z(y),\qquad a^\T z_l(y),
       \qquad x\in Q,
\end{equation}
extends in $y$ to this neighborhood with modulus, using $\log U\le C\Gam$ and the logit displacement bound, at most $e^{C(\Gam+\lambda U^2)}$.

\begin{lemma}[Comparing two computations]\label{l:compare}
At the same complex parameters $\nm v_*\le\rho$ the following estimates hold.
\begin{enumerate}
\item For two lists of equally weighted inputs paired at maximum distance $g$ in $\ell_\infty$, their readouts differ by at most $e^{C\Gam}g$.
\item If changing the law from $\mu$ to $\nu$ changes the integrals of all tests \eqref{eq:tests} evaluated at the fields of $\mu$ by at most $\tau$, the readout difference is at most $e^{C(\Gam+\lambda U^2)}\tau$.
\end{enumerate}
When uniform on this parameter ball, the same conclusions hold for real first differentials, increasing $C$.
\end{lemma}

\begin{proof}
Consider first the change of a head at fixed weights of the underlying measure, allowing the query and value fields to change by at most $e$ between two computations. Interpolate the two complex state arrays linearly, and likewise their real reference arrays. By the proof of Lemma~\ref{l:complex}, each interpolated pair is still close enough for \eqref{eq:normal}. Indeed the uniform state displacement bound is preserved by convexity, and the real states have maximum norm at most $U/2$. The derivative of the interpolated logit in the interpolation variable is at most $C(\lambda+\rho)Ue$. The derivative of the value vector is at most $Ce$. Integrating \eqref{eq:normal} bounds the head change by $C(1+(\lambda+\rho)U^2)e\le CA_*e$. The two actual preactivations lie in the indicated strip, which is convex.

For paired inputs compare their evaluated state arrays, indexing both by the same list of weights. The maximum error starts at $Cg$ and grows by at most $1+Ch_j A_*$ at step $j$. This proves the first bound. For the second compare the fields on the common real cube. First change the measure with the integrands frozen at the fields of $\mu$. The original and intermediate denominators are bounded below in modulus by $\tfrac12 e^{-\lambda U^2}$, because the complex logits remain close to the real ones under any positive reweighting. Subtract the ratios to obtain a cost at most $e^{C(\Gam+\lambda U^2)}\tau$. Here the denominator costs $2e^{\lambda U^2}$ and the intermediate normalized value is $O(U)$ by the normalized comparison. Then change the fields under $\nu$ using the preceding interpolation. The field errors satisfy
\[
      e_0=0,\qquad e_{j+1}\le(1+Ch_j A_*)e_j+Ch_j e^{C(\Gam+\lambda U^2)}\tau .
\]
Iteration and the final comparison of the mean prove the bound. Finally apply the one-variable Cauchy estimate to the readout difference at $v=q\xi$, $|q|\le\rho$. This costs at most $\rho^{-1}$, absorbed by the constants.
\end{proof}

\subsection{Two constructive encodings}

Rounding each coordinate toward zero to a dyadic step $g$ of order $\eps e^{-C\Gam}$ preserves membership in $X$. Lemma~\ref{l:compare} gives error at most $\eps$ for sufficiently large $C$, at cost $O_d(D_*)$ bits per point. This proves the precision upper bound and the first option in the joint upper bound.

For the other option take a fixed dyadic cell width $\eta$ between $\rho/(8d)$ and $\rho/(4d)$. Round each coordinate toward zero at this width to define an anchor $c$ and put $u=(x-c)/\eta$. There are at most $S_0\le e^{C\Gam}$ anchors. For every anchor and every multi-index $|\beta|\le k$, use the feature
\[
               \ind\{c(x)=c\}u^\beta .
\]
If two laws differ by at most $\Delta$ in the mean of each feature, the difference of their integrals of any frozen test \eqref{eq:tests} is bounded by
\begin{equation}\label{eq:table}
                 e^{C(\Gam+\lambda U^2)}\big(S_0\Delta+4^{-k}\big).
\end{equation}
Indeed the coefficient of $u^\beta$ in the Taylor expansion at $c$ has modulus at most $e^{C(\Gam+\lambda U^2)}(\eta/\rho)^{|\beta|}$ by the polydisc Cauchy estimate. At degree $j$ there are at most $d^j$ monomials. Sum the first $k$ degrees against the feature errors and bound each remainder under a probability measure.

Choose $K_0=\lceil C(m+\Gam+\lambda U^2)\rceil$, $k=K_0$ and $\delta=2^{-K_0}$. With $C$ sufficiently large, Lemma~\ref{l:compare} and \eqref{eq:table} give both required errors at most $\eps$ whenever $\Delta\le3\delta$. Snap each observation toward zero to the largest dyadic mesh $g_0\le\eta\delta/(k+1)$. The coarser anchor is unchanged by nesting. A telescoping product changes each monomial by at most $kg_0/\eta\le\delta$. Store the resulting feature averages rounded to multiples of $\delta$.

The decoder forms the matrix of these features on the finite lattice $G=X\cap (g_0\mathbb Z)^d$ and solves a feasibility problem. Find nonnegative weights on $G$ summing to one whose feature vector is within $\delta$ of the stored averages in maximum norm. The snapped law witnesses feasibility. Every solution has $\Delta\le3\delta$ from the original law. The decoder can run each chosen network and take its differential on this one probability distribution. This is rational linear programming after enumerating the lattice. For general $r$ we assume a membership test on the lattice. The construction may be expensive, and the theorem does not charge this workspace.

The retained table uses at most
\[
 C S_0 K_0\binom{K_0+d}{d}
      \le e^{C'\Gam}m^{d+1}
      \le e^{C'\Gam}m^d D_*
\]
bits. We used $U^2+\Gam\le e^{C''\Gam}$ and fixed $d$. Together the encodings prove the upper bounds. The error criterion covers derivatives of the substitute objective. It does not assert that an optimizer follows the same path on the two data sets.

\section{A reader with repeated amplification}\label{sec:reader}

We prove the lower bound using one-dimensional data. Additional dimensions can be set to zero. Let $1\le k\le\lfloor n/2\rfloor$, and choose positive real numbers $x_1,\ldots,x_k\in[1/4,3/4]$. Place $r_0=\lfloor n/(2k)\rfloor$ copies of each $x_i$ and each $-x_i$ in the sample, filling any remaining positions with zeros. Write
\[
          w=2r_0/n,\qquad p_0=1-kw .
\]
Then $1/2\le kw\le1$. In this section take $T$ larger than a numerical constant and $h=T/L$. Put
\[
                 r_1=\lfloor L/8\rfloor,\qquad b_1=\lceil 1/h\rceil .
\]
Each time block below uses the same step $h$. There are $5r_1+b_1\le L$ active steps, since $T\ge8$ and $L\ge8$. Pad any remaining steps by zero updates. The whole construction uses four coordinates, written $(x,v,z,y)$. Initialize them at
\[
                           (x,x,x-q,0)
\]
for a threshold $q\in[1/4,3/4]$. Initialization and every subsequent parameter satisfy the bounds even for $B_*=1$.

\smallhead{Prepare keys.}
In the first $r_1$ steps add $h\tanh x$ to $v$ alone. Positive key magnitudes then equal
\begin{equation}\label{eq:keys}
                   a_i=x_i+r_1 h\tanh x_i,\qquad
                   cT\le a_i\le CT .
\end{equation}
The negative keys mirror them. The key coordinate is frozen thereafter.

\smallhead{Compare each point.}
For $2r_1$ steps update $z\leftarrow z+hF(z)$, with the same scalar function in each step. If $\lambda T^2<1$ use $F(z)=\tanh z$ and just the local update. If $\lambda T^2\ge1$ use
\begin{equation}\label{eq:amp}
 H(z)=\frac{\sum_i w a_i\sinh(\lambda a_i z)}
                 {p_0+\sum_i w\cosh(\lambda a_i z)},\qquad
                         F(z)=\tanh H(z).
\end{equation}
For this choice the score is $\lambda z v'$ for query coordinate $z$ and source key $v'$. The value is the same $v'$. Thus \eqref{eq:amp} is exactly a head in \eqref{eq:head}. A single nonzero entry of $P$ suffices, and $C,D$ can each select one coordinate. Write $\Phi(z)$ for the result of these $2r_1$ updates started at $z$. It depends on the key magnitudes of the whole sample in the attention case.

\smallhead{Broadcast and amplify again.}
Let $\overline z$ be the mean of the computed $z$ coordinates including any zero-input observations. In $b_1$ steps with $P=0$ add
\[
                   h\tanh\!\left(\frac{\overline z}{4Tb_1h}+b_0\right)
\]
to $y$ alone. This uses a uniform head reading $z$. The scalar bias $|b_0|\le1$ will be specified when comparing a pair of data sets. Every $y$ is now identical. Run the same $2r_1$ amplifier steps on $y$ in place of $z$, using the frozen keys. Read the final mean $y$.

\smallhead{Gain at balance.}
At zero the score distribution in \eqref{eq:amp} is uniform over observations, and
\[
 F'(0)=\lambda\sum_i w a_i^2
\]
in the attention case. The local alternative has $F'(0)=1$. Thus in the selected branch $F'(0)\asymp1+\lambda T^2$ and
\[
           \log \Phi'(0)=2r_1\log(1+hF'(0))\asymp\Gam .
\]
We need more than this calculation. Other points can move simultaneously, and by moving their keys they change the reader acting on every point. The next two lemmas control the finite changes.

\subsection{Growth near the target}

\begin{lemma}\label{l:grow}
For some absolute $\gamma>0$, with $G=e^{\gamma\Gam}$, the amplifier is odd and increasing and satisfies
\begin{equation}\label{eq:grow}
               |\Phi(z)|\ge cT\min\{1,G|z|\}\qquad (|z|\le1).
\end{equation}
The bound is uniform over the permitted key magnitudes and multiplicities in the construction.
\end{lemma}

\begin{proof}
In \eqref{eq:amp}, $H'(z)$ is $\lambda$ times the variance of the key under its softmax tilt. Oddness and monotonicity follow. For $z\ge0$, the nonzero keys have tilted mass at least $kw\ge1/2$. Conditioned on the magnitude $a_i$, the tilted key has mean $a_i\tanh(\lambda a_i z)$. Therefore
\[
 H(z)\ge cT\tanh(c\lambda Tz),\qquad
 F(z)\ge c\min\{1,(1+\lambda T^2)z\}
\]
in the attention branch. The last inequality uses $\lambda T^2\ge1$ and $\tanh u\ge c\min(1,u)$ for $u\ge0$. The same bound on $F$ holds in the local branch.

Put $A_0=1+\lambda T^2$. In the first $r_1$ steps a positive state grows by a factor at least $1+chA_0$ per step until reaching $1/A_0$. It never decreases. Because $r_1\ge L/16$,
\[
                (1+chA_0)^{r_1}\ge e^{\gamma\Gam}
\]
for a fixed sufficiently small $\gamma$. The state is therefore at least $\min(1/A_0,Gz)$ halfway through. Each of the remaining steps adds at least $ch\min(1,A_0Gz)$. Since $r_1h\ge T/16$, this proves \eqref{eq:grow}.
\end{proof}

\subsection{Controlling every other point}

For a differentiable path of data, a dot will now denote differentiation along that path. Let $\omega$ bound the speeds $|\dot x_i|$ of all positive magnitudes. Along the whole path the keys are recomputed by \eqref{eq:keys}. In particular,
\begin{equation}\label{eq:keymotion}
                       |\dot a_i|/a_i\le C\omega .
\end{equation}

\begin{lemma}[The effect of changing the shared keys]\label{l:relative}
For sufficiently large $T$, on $0<z\le2T$ one has
\begin{equation}\label{eq:elastic}
 0\le \frac{zF'(z)}{F(z)}\le1,\qquad
             \left|\frac{\dot F(z)}{F(z)}\right|\le C\omega ,
\end{equation}
where the dot in the second inequality changes the data at fixed argument. Consequently, if $z_0$ also moves with $0<|z_0|\le3/2$, then
\begin{equation}\label{eq:away}
 \left|\frac{\ud}{\ud t}\log|\Phi(z_0)|\right|
 \le \frac{|\dot z_0|}{|z_0|}+C\omega\log\frac{2T}{|z_0|}.
\end{equation}
Here $t$ denotes the path parameter.
\end{lemma}

\begin{proof}
For $F(z)=\tanh z$ the first assertion follows from concavity and the second from independence of the keys. Consider \eqref{eq:amp} and put $u_i=\lambda a_i z$, $u=\max_i u_i$. Logarithmically differentiating the positive numerator and denominator of $H$ gives
\[
 0\le \frac{zH'(z)}{H(z)}
       \le \max_i u_i\coth u_i\le 1+u^2 .
\]
The first inequality follows from the variance identity. For the last, $(1+t^2)\sinh t-t\cosh t$ is nonnegative for $t\ge0$, as seen by differentiation. We also have
\begin{equation}\label{eq:suppress}
 \frac{H\tanh'(H)}{\tanh(H)}
              =\frac{2H}{\sinh(2H)}\le(1+2H^2/3)^{-1}.
\end{equation}
If $u\le1$, the key magnitudes are within a constant ratio, so the lower bound in the proof of Lemma~\ref{l:grow} gives $H\ge cTu$. For large $T$, \eqref{eq:suppress} cancels the entire factor $1+u^2$. If $u>1$, then $H\ge cT$ while $u\le C T^2$. Now $2H/\sinh(2H)\le CT e^{-cT}$, again sufficient. This proves the first part of \eqref{eq:elastic}.

For variations in the keys at fixed $z$, \eqref{eq:keymotion} bounds the logarithmic derivative of each positive numerator term of $H$ by $C\omega(1+u_i\coth u_i)$ in absolute value. Each nonconstant denominator term costs at most $C\omega u_i$. The log derivative of a positive sum is a convex average of the individual log derivatives. The same two ranges of $u$ and the factor $2H/\sinh(2H)$ give the second part of \eqref{eq:elastic}.

By oddness it suffices to follow a positive argument, which stays at most $3/2+2r_1h\le2T$. The update $z_+=z+hF(z)$ obeys
\[
 \frac{|\dot z_+|}{z_+}
 \le \frac{|\dot z|}{z}\frac{z(1+hF'(z))}{z_+}
           +C\omega\frac{hF(z)}{z_+}
 \le \frac{|\dot z|}{z}+C\omega\log(z_+/z).
\]
The last inequality uses $1-a^{-1}\le\log a$ for $a\ge1$. The logarithms telescope, which proves \eqref{eq:away}.
\end{proof}

A bound obtained by applying the largest Jacobian at every step to every observation would miss the distinction between \eqref{eq:grow} and \eqref{eq:away}. The latter also accounts for all key movements, even though the empirical mean is taken only after the first round of amplification.

\section{From amplification to storage}\label{sec:lower}

\begin{proposition}[Independently movable observations]\label{p:family}
For $\Gam$ sufficiently large and every positive integer
\[
                     k\le \min\{\lfloor n/2\rfloor,e^{a\Gam}\},
\]
where $a>0$ is an absolute constant, there exist at least $\exp(c kD_*)$ empirical laws of length $n$ on the real line. Any two are separated by more than $2\eps$ by a common reader of Section~\ref{sec:reader}. The reader may depend on the pair.
\end{proposition}

\begin{proof}
Take $\gamma$ as in Lemma~\ref{l:grow} and choose fixed exponents $0<2a<b<c_1<\gamma$. Split $[1/4,3/4]$ into $k$ equal intervals. In the middle of each interval place a short interval of length
\[
                  W=e^{-b\Gam}
\]
and choose $x_i$ independently on a grid of spacing $s_0=\eps e^{-c_1\Gam}$ inside it. For sufficiently large $\Gam$ each short interval fits well inside its cell. Including the left endpoint of each short interval, the log number of choices per point is at least $(c_1-b)\Gam+\log(1/\eps)$.

For two different choices pick $i_*$ with maximum displacement $\omega=|x_{i_*}-x'_{i_*}|$, and set $q=(x_{i_*}+x'_{i_*})/2$. The two positive target points start the comparator at $\pm\omega/2$. Their outputs have opposite signs, even with different keys in the two computations. Since $r_0/n\ge1/(4k)$, their contribution to the difference of the means has magnitude at least
\begin{equation}\label{eq:target}
                \frac{cT}{k}\min\{1,G\omega\}.
\end{equation}

Interpolate all positive magnitudes linearly between the data sets on $[0,1]$. Hold $q$ fixed. Every other token, including the negative partner of the target, is at distance between $c/k$ and $3/2$ from $q$ throughout. Its displacement speed is at most $\omega$. Lemma~\ref{l:relative} and $|\Phi|\le2T$ bound the change of each such comparator output by $CT\omega(k+\log(2kT))$. Their total contribution to the \emph{mean} satisfies the same bound. Relative to \eqref{eq:target} this is at most
\begin{equation}\label{eq:cross}
           Ck\big(k+\log(2kT)\big)(W+G^{-1}).
\end{equation}
It tends to zero uniformly, since $\log T\le\Gam$, $k\le e^{a\Gam}$ and $2a<b<\gamma$. In particular the two means differ by at least half the bound in \eqref{eq:target}. By $\omega\ge s_0$ this gives
\begin{equation}\label{eq:mean}
                    |\overline z-\overline z'|\ge cT\eps/k .
\end{equation}

Take the common broadcast bias
\[
                    b_0=-\frac{\overline z+\overline z'}{8Tb_1h}.
\]
Its magnitude is at most one because both means have modulus at most $2T$ and $b_1h\ge1$. After broadcasting, the two uniform $y$ values have opposite signs and magnitudes
\[
           b_1 h\tanh\!\left(\frac{|\overline z-\overline z'|}{8Tb_1h}\right)
          \ \in\ [c\eps/k,\,1/2] .
\]
The second amplifier preserves the signs and gives a final gap at least $cT\min\{1,c'G\eps/k\}$. This exceeds $2\eps$ for sufficiently large $\Gam$ and sufficiently small fixed $\eps_0$, uniformly for $0<\eps\le\eps_0$. Indeed $G/k\ge e^{(\gamma-a)\Gam}$ and $T$ diverges with $\Gam$ because $\Gam\le T+T^3$. The observations lie in $X$ after padding with zeros. All four coordinates in the reader use admissible row norms and the readout selects just $y$.
\end{proof}

\smallhead{Why the bias may depend on both data sets.}
A single message must answer every permitted model. If it were successful for both inputs, running the same model on it would have to give one number within $\eps$ of both true values. Pairwise separation therefore suffices. This argument does not require finding a distinguishing reader given the message, nor does it give a training procedure for finding one. The only data-dependent model parameters are the two scalars $q$ and $b_0$.

\smallhead{Finite specifications.}
One may increase the separation requirement to $4\eps$ in Proposition~\ref{p:family} by increasing the lower cutoff on $\Gam$ and decreasing $\eps_0$. Lemma~\ref{l:complex} and the Cauchy estimate bound model derivatives by $e^{C\Gam}$, uniformly along the allowed intervals for $q,b_0$. Rounding these two choices toward zero to mesh $\eps e^{-C'\Gam}$ therefore preserves separation above $2\eps$. This costs $O(D_*)$ bits per chosen scalar. The public $T,L,\lambda$ still specify the rest of the model. The same Lipschitz bound retains separation on an admissible rectangle in $(q,b_0)$ of area at least $c\eps^2 e^{-C\Gam}$, using one-sided intervals at boundaries. This is a statement about two parameters with all other weights fixed. It gives no frequency estimate for trained models.

\subsection{The bounded-time component}\label{sec:ridge}

For completeness we recall the real ridge argument of \cite{stable} in the form needed here. For any $\nm u_s\le1$ the read
\[
                      F_\mu(u)=\int\tanh(u^\T x)\,\ud\mu(x)
\]
is available with $L$ equal steps. Keep $u^\T x$ in one frozen coordinate and add $h\tanh(u^\T x)$ per step to a second coordinate initialized at zero. Read that coordinate with weight $1/T$. This uses no head.

\begin{lemma}\label{l:ridge}
These reads alone separate $\exp(\Omega_d(m\min\{n,m^d\}))$ length-$n$ empirical laws pairwise by more than $2\eps$.
\end{lemma}

\begin{proof}
First, if two responses are within $2\eps$ for all $u$, all moments of odd total degree up to $c_2m$ differ by at most $\eps^{1/3}$ for sufficiently small $c_2>0$. Indeed write $\tanh z=\sum_{i\ge0}(-1)^i a_i z^{2i+1}$. The equation $y'=1-y^2$ gives $a_0=1$ and $(2i+1)a_i=\sum_{j<i}a_ja_{i-1-j}$ for $i\ge1$, hence $3^{-i}\le a_i\le1$ by induction. Set $u=v/(64d)$ with $v\in[-1,1]^d$. Truncating the difference at degree $M=\lceil m/\log64\rceil$ leaves a polynomial of supremum norm at most $4\eps$ by the geometric tail. Every monomial coefficient has magnitude at most
\[
              4\eps\,2^d(M+1)^d3^M\le\eps^{1/2}.
\]
To see this, tensor Chebyshev coefficients are bounded by $2^d$ times the supremum norm by cosine orthogonality, and only total degrees up to $M$ occur. The recurrence $T_{j+1}=2vT_j-T_{j-1}$ bounds the sum of absolute monomial coefficients of $T_j$ by $3^j$. For odd degree $b$ the monomial coefficient equals the corresponding moment difference times a factor of modulus at least $(64d\sqrt3)^{-b}$ by the multinomial formula. Taking $c_2$ small proves the moment implication.

Take $p=\min(\lfloor n^{1/d}\rfloor,\lfloor c_3m\rfloor)$ and the grid of $p^d$ points with coordinate levels $r_i=(p+i)/(4dp)$, $1\le i\le p$. Replicate each point either $\lfloor n/p^d\rfloor$ or $\lceil n/p^d\rceil$ times to obtain exactly $n$ observations, with fixed weights $w_i\ge1/(2p^d)$ indexed by the grid points. Displace the first coordinate of each distinct point independently by $\theta_i$ in $[0,e^{-C_2 p}]$. These rows have $\ell_1$ norm at most $3/4$ if $C_2$ is large.

Consider the $p^d$ moments of $x_1^{2\beta_1+1}\prod_{j>1}x_j^{2\beta_j}$, $0\le\beta_j<p$. Their Jacobian at zero displacement is
\[
       J=\diag(2\beta_1+1)V^{\otimes d}\diag(w_i),
           \qquad V_{a,j}=r_j^{2a},\quad 0\le a<p .
\]
Its inverse has maximum row sum at most $e^{C_1p}$. In fact each row of $V^{-1}$ consists of the coefficients of a Lagrange polynomial at $r_j^2$. The node differences are at least $|i-j|/(8d^2p)$, giving an absolute row sum at most
$(16d^2p)^{p-1}/((j-1)!(p-j)!)\le(64ed^2)^{p-1}$, also valid at $p=1$. Tensor products multiply this bound.

The derivative differs from $J$ in maximum row sum by at most $4p^2e^{-C_2p}$ throughout the displacement cube by differentiating the varying powers twice and summing their weights. Choose $C_2\ge C_1$ large enough to make this at most $e^{-C_1p}/2$. Integrating after subtracting $J$ on any segment shows that some moment differs by at least $e^{-C_1p}\nm{\theta-\theta'}_\infty/2$. Take $c_3$ small enough that $2dp\le c_2 m$ and $e^{-C_2p}\ge\eps^{1/16}$ for small $\eps$. A grid of spacing $\eps^{1/4}$ supplies $\exp(\Omega(m))$ choices per shift. Two distinct choices then differ by at least $\eps^{5/16}/2>\eps^{1/3}$ in one tested moment. The moment implication gives the claimed response packing.
\end{proof}

\subsection{Counting messages}

\begin{proof}[Conclusion of Theorem~\ref{t:main}]
For a finite packing and randomized algorithms, fix a complete random tape successful on at least two thirds of a uniformly drawn packing, by averaging. No two successful members can share a message. Taking the logarithm of the packing size yields a bit lower bound up to constant factors. This applies to variable-length strings with a worst-case length bound as well.

When $\Gam$ is sufficiently large, choose the largest permitted $k$ in Proposition~\ref{p:family}. The resulting lower bound is $cD_*\min(n,e^{a\Gam})$. Lemma~\ref{l:ridge} supplies $cm\min(n,m^d)$ at every $\Gam$. If $m\ge\Gam$, taking the larger bound gives the left side of \eqref{eq:sandwich}, up to fixed constants. If $m<\Gam$, then $m^d\le\Gam^d\le C e^{a\Gam}$, so the first bound suffices. For bounded $\Gam$ the ridge bound alone suffices since $D_*=O(m)$ in that range. In the bounded-$\Gam$ case the term $D_*\min\{n,e^{c\Gam}\}$ alone can also be obtained by repeating a single one-dimensional point and querying its mean.

For the rowwise restriction, take $k=1$ in Proposition~\ref{p:family}. The locations of the positive copies, negative copies and zeros are fixed. For a given random tape, the sequence of codewords has at most $2^{2b}$ possibilities because only $Q(x)$ and $Q(-x)$ vary. Thus $b\ge cD_*$. For bounded $\Gam$ take a repeated scalar observed through a linear read. A grid of spacing $3\eps$ gives the lower bound $b=\Omega(m)$ there. This proves \eqref{eq:precision}.
\end{proof}

The common map in \eqref{eq:precision} is important. An encoder allowed to send different pieces of the same real number at different occurrences would not obey the two-codeword counting argument. The joint bound has no rowwise restriction. For $n=1$ the score cancels from the ratio at every step, which is why Theorem~\ref{t:main} excludes that case.

\subsection{Positive supports and the entropy of empirical laws}

\begin{corollary}[Universal positive support]\label{cor:support}
Every sample has a probability rule on at most $\min(n,Cm^d e^{C\Gam})$ original observations preserving all values and first differentials within $\eps$. If $\Gam\ge C_0\log(2n)$ for sufficiently large $C_0$, some samples require $\Omega(n)$ atoms even for values alone. This holds for arbitrary positive real weights and even if the atoms may be placed anywhere in $X$.
\end{corollary}
\begin{proof}
The mean of the feature vectors used in \eqref{eq:table} is a convex combination of these vectors. In dimension $M=S_0\binom{K_0+d}{d}$ Carath\'eodory's theorem retains at most $M+1$ original points with exact feature means. Equivalently, whenever the augmented vectors with final coordinate one are dependent, shift the weights along a dependence until one vanishes. Lemma~\ref{l:compare} gives the conclusion. This existence argument does not recover original observations from the rounded message.

For the converse, it would be incorrect simply to count real weights as a fixed number of bits. Suppose every sample admitted a rule on $k\le n$ atoms. Round its locations toward zero to mesh $\eta=\eps e^{-C_1\Gam}$, costing $O(kD_*)$ bits and changing every value by at most $\eps/3$ by the paired argument in Lemma~\ref{l:compare}, valid with any common weights. Now discard weights below $\eta e^{-4\lambda U^2}/n$, renormalizing the others. At most $\eta$ raw mass was removed. At any fixed fields, the fraction removed from a tilted average is at most $\eta e^{-4\lambda U^2}e^{2\lambda U^2}\le\eta$. Round remaining weights down on a multiplicative grid with ratio $1+\eta$ and renormalize. At fixed fields this changes each tilted probability by at most a relative $C\eta$, since the common scaling cancels. Both steps together perturb each head by $O(U\eta)$ and the final weighting by $O(U\eta)$. For the moving fields use the same interpolation estimate as in Lemma~\ref{l:compare} on the whole cube and iterate \eqref{eq:product}. These changes cost at most $e^{C\Gam}\eta\le\eps/3$ with sufficiently large $C_1$.

Each nonzero grid index needs only
\[
 O\big(\log(2+(\log n+\lambda U^2+\log(1/\eta))/\eta)\big)=O(D_*)
\]
bits since $\log n=O(\Gam)$ and $\log U=O(\Gam)$. Unused entries get a zero flag. Thus $O(kD_*)$ bits would suffice at error $2\eps$. The value-only packing in Theorem~\ref{t:main}, with its fixed separation enlarged if necessary, requires $\Omega(nD_*)$ bits. This proves the lower bound for universal positive rules evaluated by the prescribed networks.
\end{proof}

\smallhead{Entropy interpretation.}
On length-$n$ empirical laws define $d_V(\mu,\nu)=\sup_\theta|J_\mu(\theta)-J_\nu(\theta)|$ and let $d_{V,1}$ also take the maximum over the unit directional tests. These are pseudometrics. The bounds in \eqref{eq:sandwich} hold for the logarithm of either covering number at radius $\eps$. The proof constructs a separated family for $d_V$ and a deterministic response cover for $d_{V,1}$. To obtain centers in the empirical class, encode at radius $\eps/2$ and choose one empirical representative per occupied message. This costs the same order. The tests depend nonlinearly on the law through the states, so a classical integral probability metric with a fixed test family does not follow automatically. Worst-case storage entropy by itself implies no random-sample generalization barrier.

\subsection{Which channels grow?}\label{sec:saturate}

Apply $\sigma=\tanh$ coordinatewise to both arguments of the score, replacing it by $\sigma(z(x))^\T P\sigma(z(y))$. In version Q leave the values linear. In version V also replace $Dz(y)$ by $D\sigma(z(y))$. The local residual term $Bz$ and the final readout remain unchanged. These are explicit saturating models. Neither operation centers or rescales a whole layer.

\begin{theorem}[Saturating score and value channels]\label{thm:saturation}
Theorem~\ref{t:main} holds in the two versions with $\Gam$ replaced throughout, including in $D_*$, by
\[
 \Gam_Q=L\log(1+(T+\lambda T^2)/L),\qquad
 \Gam_V=L\log(1+T/L)
\]
respectively. At $\lambda=1$ and $L\ge T^3$, the corresponding transition scales for $T$ are $(\log n)^{1/2}$ and $\log n$.
\end{theorem}
\begin{proof}
For the upper bound, take $V_0=U$ in Q and $V_0=1$ in V. In the complex tube of Lemma~\ref{l:complex}, require also that the imaginary parts of state coordinates stay below $\pi/4$. The saturated maps are bounded by one there with derivative bounded by two. Real logits are bounded by $\lambda$ and their displacements by $C(\lambda e_j+\rho)$. Value displacements are at most $C(e_j+V_0\rho)$. Thus the preactivation comparison gives
\[
 e_{j+1}\le(1+Ch_j(1+\lambda V_0))e_j+Ch_j U\rho .
\]
The product is bounded by $\exp(C\Gam_Q)$ or $\exp(C\Gam_V)$ respectively, since $\lambda\le1$. Choosing the radius with the corresponding exponent closes the tube induction. The same interpolation at fixed parameters applies to paired data and to changing fields. Frozen-integrand changes now pay at most $CU\tau$ since the denominators are bounded below by a constant. All tests have modulus $O(U)$. Cauchy estimates and both encodings therefore go through with the indicated exponent and $K_0$ of order $m$ plus that exponent. The head-free ridge packing is common to both versions.

For Q use the same prepared keys, linear values and uniform broadcast. Use the local branch if $\lambda T<1$. Otherwise replace $\lambda a_i z$ in \eqref{eq:amp} by
$u_i=\lambda\tanh(a_i)\tanh z$. For $z\ge0$ the tilted nonzero mass is at least $1/2$, so $H\ge cT\tanh(c\lambda\tanh z)$. Hence $F(z)\ge c\min(1,(1+\lambda T)z)$ in the scored branch. Monotonicity follows by taking the covariance of the signed key with its increasing transform under the tilt. As $z(\tanh z)'/\tanh z\le1$, the bound $zH'/H\le1+u^2$ with $u=\max u_i\le1$ persists. Here $H\ge cTu$. Also $|\dot u_i|/u_i\le C\omega$ at fixed $z>0$ by \eqref{eq:keymotion} and the same elasticity bound. The suppression inequality \eqref{eq:suppress} therefore gives both assertions in \eqref{eq:elastic} for large $T$. The amplification and moving-point arguments apply with $A_0=1+\lambda T$ and $\Gam_Q$.

For V take the local comparator and final amplifier $F(z)=\tanh z$ regardless of $\lambda$. This gives \eqref{eq:grow} and \eqref{eq:away} with $\Gam_V$. The uniform broadcast now reads $M$, the mean of $\tanh(\Phi(x-q))$. The target contributes at least $c k^{-1}\min(1,G\omega)$ in absolute difference, since $\tanh u\ge c\min(1,u)$ for positive $u$. For every other point the displacement bound is $C\omega(k+\log(2kT))$ by \eqref{eq:away} and boundedness of $u\tanh'(u)$. Thus the ratio estimate \eqref{eq:cross} still applies, giving $|M-M'|\ge c\eps/k$. Use broadcast coefficient $1/(4b_1h)$ and common bias $-(M+M')/(8b_1h)$. Both are admissible, and the resulting uniform states have opposite signs and magnitudes between $c\eps/k$ and $1/2$. The second amplifier and unchanged counting argument finish the proof.
\end{proof}

The proof isolates the roles of growing keys and growing values. It does not cover standard LayerNorm, RMSNorm or a post-residual normalization step. Their dependence on all coordinates or on the step count requires separate stability and lower-bound arguments.

\section{A finite example in which rounding erases the answer}\label{sec:test}

The proof has no practical claim about its unspecified constants. We tested the lower construction directly, first as a diagnostic of the effect of other moving keys and then with a rigorous finite example. The construction deliberately chooses a query to distinguish a pair. None of the tests measures generalization or prevalence of the phenomenon in trained models.

\subsection{Paired stress test}

Take $d=1$, $n=17$ and the eight midpoints $c_i=(9+2i)/32$, $0\le i<8$. Pair every positive magnitude with its negative and add a zero. Use $q=c_3$. In the two inputs take
\begin{equation}\label{eq:finite}
       x_i^\pm=c_i\pm s_i\,2^{-b-1},\qquad
       s_3=1,\quad s_i=-1\ (i\ne3).
\end{equation}
Thus every other positive magnitude moves in the direction opposite to the target movement. We recompute all keys separately. Use the four-coordinate schedule of Section~\ref{sec:reader} with the common midpoint bias in Proposition~\ref{p:family}, comparing the $\lambda=1$ and $\lambda=0$ readers. We tested $T=8,16,32,64$, $L=T,T^2$ and $b=12,24,40$. We used binary64 and shifted softmax sums on CPU.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}rr rrr rrr@{}}
\toprule
 & &\multicolumn{3}{c}{Uniform averaging}&\multicolumn{3}{c}{Score budget one}\\
\cmidrule(lr){3-5}\cmidrule(l){6-8}
$T$ & $L$ & $b=12$ & $24$ & $40$ & $b=12$ & $24$ & $40$\\
\midrule
8 &8        &$-2.27\,10^{-5}$&$-5.54\,10^{-9}$&$-8.45\,10^{-14}$&$5.51\,10^{-6}$&$1.34\,10^{-9}$&$2.04\,10^{-14}$\\
8 &64       &$-6.05\,10^{-5}$&$-1.48\,10^{-8}$&$-2.25\,10^{-13}$&$-7.96\,10^{-6}$&$-1.94\,10^{-9}$&$-2.97\,10^{-14}$\\
16&16       &$-1.50\,10^{-4}$&$-3.67\,10^{-8}$&$-5.59\,10^{-13}$&$.000836$&$2.04\,10^{-7}$&$3.12\,10^{-12}$\\
16&256      &$-6.84\,10^{-5}$&$-1.67\,10^{-8}$&$-2.55\,10^{-13}$&$.678$&$.000188$&$2.87\,10^{-9}$\\
32&32       &$.00504$&$1.23\,10^{-6}$&$1.88\,10^{-11}$&$10.76$&$6.63$&$.00325$\\
32&1024     &$.736$&$.000187$&$2.85\,10^{-9}$&$14.49$&$14.37$&$14.14$\\
64&64       &$12.75$&$.0587$&$8.96\,10^{-7}$&$29.60$&$29.38$&$28.98$\\
64&4096     &$20.59$&$13.55$&$.0129$&$31.71$&$31.70$&$31.70$\\
\bottomrule
\end{tabular}
\caption{Signed differences $J_+-J_-$ of the final empirical reads. A negative entry means that the other moving points outweighed the intended positive response. A magnitude above $.02$ suffices for a pair obstruction at error $.01$.}\label{tab:run}
\end{table}

Of 24 settings per reader, 12 passed the $.02$ gap test for the scored reader and five passed for the uniform reader. At shorter times the collective change of the other observations can dominate. Three scored and twelve uniform gaps had the reverse sign. The output itself can grow with $T$ under \eqref{eq:budget}. The values in Table~\ref{tab:run} are absolute-scale gaps, with no normalization by this larger attainable range.

A separate calculation evaluated the log derivative in the common broadcast bias at a center for which $y=0$, using the unshifted midpoints. Its exact formula is
\[
             \log(b_1h)+2r_1\log(1+h F'(0)).
\]
At $T=512$, $L=T,T^2,T^3,T^4$ the scored log derivatives were about $867$, $65\,337$, $111\,883$ and $112\,070$. The uniform ones were about $88.7$, $127.9$, $128.0$ and $128.0$. These are evaluations of a formula. The longest schedules were not unrolled. The ratio between the scored log derivative and $\Gam$ can be small at these constants.

\subsection{A certified gap with identical rounded observations}

A 100-decimal-digit implementation of the symmetric key expression independently checked the scored reader at $T=16,L=256$ and $b=12,40,80$. At the first two offsets its gaps differed from the binary64 calculations by less than $1.5\cdot10^{-14}$. The last pair became identical in binary64, but its higher-precision gap was only about $2.61\cdot10^{-21}$. In an exploratory follow-up at $T=32,L=1024$, the same $b=80$ offset gave a gap above seven. The smaller $b=160$ offset gave only $1.33\cdot10^{-17}$. We then fixed a dyadic bias and verified the large gap by integer intervals.

\begin{proposition}\label{p:cert}
In \eqref{eq:finite} set $b=80$. Use $T=32$, $L=1024$, $\lambda=1$, $q=15/32$ and broadcast bias
\[
                        b_0=148336015383547\cdot 2^{-52}.
\]
With the scored amplifier and all other coefficients specified in Section~\ref{sec:reader}, the two empirical reads satisfy
\[
                J_+-J_-\in[7.230168970433,\ 7.230168970434].
\]
Every pair of corresponding input coordinates rounds to the same nearest binary64 number. All model coefficients, including the step sizes and biases, are exactly representable in binary64.
\end{proposition}

\begin{proof}[Proof by reproducible integer arithmetic]
The sixteen nonzero coordinates have magnitude at least $1/4$. The displacement $2^{-81}$ is less than half the binary64 spacing on either side of every midpoint. The seventeenth coordinate stays exactly zero. The model uses $h=1/32$, $r_1=128$, $b_1=32$ and broadcast coefficient $1/128$. The claim concerns exact evaluation of that common model.

The supplied \emph{certificate.py} evaluates closed intervals with endpoints in units of $2^{-256}$ and all divisions rounded outwards. To enclose $e^t$ for $0\le t\le128$, divide by $2^{10}$, use the Taylor polynomial through degree 48 in Horner order and square ten times. Before squaring, one extra unit on either side covers the remainder because $2(1/8)^{49}/49!<2^{-256}$. Obtain negative exponentials by reciprocal and $\tanh t$ for positive $t$ by the increasing ratio $(e^{2t}-1)/(e^{2t}+1)$. Use oddness for negative arguments. The code checks the argument range at every exponential.

For a nonnegative query $z$, use \eqref{eq:amp} with numerator $\sum_i a_i(e^{a_i z}-e^{-a_i z})$ and denominator $1+\sum_i(e^{a_i z}+e^{-a_i z})$. The lower numerator can be clipped at zero by positivity. Divide the lower numerator by the upper denominator and conversely. For an interval of queries, evaluate its endpoints separately, using monotonicity in $z$ for every fixed choice of keys. Apply 256 updates to each initial comparator state, take the 17-point mean and apply the common bias. The 32 broadcast increments have identical preactivation and total time one. Apply 256 further updates to the resulting uniform state. The enclosures for the two individual reads in units of $10^{-12}$ are
\[
 \begin{array}{ll}
 J_-:&[-3615085288353,-3615085288352],\\
 J_+:&[3615083682081,3615083682082].
 \end{array}
\]
Subtract the original dyadic intervals before rounding the gap endpoints outwards to obtain the stated interval.
\end{proof}

\smallhead{A certified change of descent direction.}
For the scalar parameter $b_0$ and squared objective $J^2/2$, the two exact gradients have opposite signs and absolute values above three. In fact the broadcast produces $\tanh(\bar z/128+b_0)$ after a total time of one. Its derivative in $b_0$ is one minus its square. The directed integer computation in \emph{gradient\_sign.py} encloses the preactivation from the same two bounds on $\bar z$ and checks this derivative exceeds $0.99$ on each input. Every subsequent update multiplies this derivative by $1+hF'(y)\ge1$, since the frozen keys are independent of the broadcast bias and $F$ is increasing. Multiplication by the opposite-signed reads in the proposition proves the claim. The conclusion concerns this one trainable coordinate. The value gap divided by $T$ exceeds $0.2259$, or $0.2190$ if divided by $1+T$.

The proposition isolates a loss at input storage. No arithmetic performed after seeing only the rounded points can give simultaneous absolute error below $3.61$ on both inputs for this query. It does not show that ordinary data require more than binary64, or that a real training procedure will select such a sharply centered comparison.

\section{Limits and open questions}

The cubic time scale uses a growing state radius and unnormalized bilinear scores. Theorem~\ref{thm:saturation} changes the power by saturating specified channels. Bounds on every hidden coordinate throughout time, score clipping or layer normalization can change the amplification mechanism. The result concerns weights constrained by absolute row sums and total score mass. Increasing width under different norm constraints need not preserve the same comparison. The proof treats unordered observations and gives no matching law for causal streams, growing input dimension, relative error or noisy observations.

The constructive upper bound may require a very fine reconstruction lattice. It addresses information after storage and leaves both decoder cost and robust finite-precision evaluation open. The lower construction selects parameters to expose the distinction between two histories. It does not assert that measurements drawn independently of the data have comparable sensitivity. A natural question is whether a fixed task and an explicit learning rule force the same precision. Another is to determine the exact exponent of joint memory in the intermediate region of \eqref{eq:sandwich}.

\smallhead{Reproduction.}
In the accompanying \emph{zdepth} directory run \emph{python -B depth.py} for the fixed protocol and \emph{python -B followup.py} for the exploratory high-precision comparison. These require NumPy and mpmath. The standalone \emph{python -B certificate.py} uses only Python integers and the standard library. It needs no numerical output from the other scripts. The directory includes all input generation rules and CSV results.


\begingroup\small
\begin{thebibliography}{99}
\bibitem{karnin} Z. Karnin and E. Liberty. \href{https://proceedings.mlr.press/v99/karnin19a.html}{Discrepancy, Coresets, and Sketches in Machine Learning}. COLT, 2019.
\bibitem{tukan} M. Tukan, S. Zhou, A. Maalouf, D. Rus, V. Braverman and D. Feldman. \href{https://proceedings.mlr.press/v202/tukan23a.html}{Provable Data Subset Selection For Efficient Neural Networks Training}. ICML, 2023.
\bibitem{liberty} E. Liberty, A. Andoni and E. Kleiner. Nearly Optimal Attention Coresets. \arx{2605.05602}.
\bibitem{wang} X. Wang. How Much Cache Does Reasoning Need? Depth-Cache Tradeoffs in KV-Compressed Transformers. \arx{2604.17935}.
\bibitem{unmasked} K. Tyagi. \emph{Storing data before choosing the network}. Companion manuscript, 2027.
\bibitem{stable} K. Tyagi. \emph{Stable compression before training}. Companion manuscript, 2027.
\bibitem{causal} K. Tyagi. \emph{Choosing a causal network after the stream}. Companion manuscript, 2027.
\bibitem{kim} H. Kim, G. Papamakarios and A. Mnih. \href{https://proceedings.mlr.press/v139/kim21i.html}{The Lipschitz Constant of Self-Attention}. ICML, 2021.
\bibitem{castin} V. Castin, P. Ablin and G. Peyr\'e. \href{https://proceedings.mlr.press/v235/castin24a.html}{How Smooth Is Attention?} ICML, 2024.
\bibitem{emadi} S. M. Emadi. Exact Attention Sensitivity and the Geometry of Transformer Stability. \arx{2602.18849}.
\bibitem{furuya} T. Furuya, D. Murari and C.-B. Sch\"onlieb. \href{https://proceedings.mlr.press/v306/furuya26a.html}{Approximation Theory for Lipschitz Continuous Transformers}. ICML, 2026.
\bibitem{kawata} R. Kawata and T. Suzuki. Transformers as Measure-Theoretic Associative Memory: A Statistical Perspective and Minimax Optimality. \arx{2602.01863}.
\bibitem{miller} J. Miller and M. Hardt. Stable Recurrent Models. \arx{1805.10369}.
\bibitem{sander} M. E. Sander, P. Ablin and G. Peyr\'e. Do Residual Neural Networks discretize Neural Ordinary Differential Equations? \arx{2205.14612}.
\bibitem{hahn} M. Hahn and M. Rofin. Why are Sensitive Functions Hard for Transformers? \arx{2402.09963}.
\bibitem{sanford} C. Sanford, D. Hsu and M. Telgarsky. Transformers, parallel computation, and logarithmic depth. \arx{2402.09268}.
\bibitem{chen} S. Chen, Z. Lin, Y. Polyanskiy and P. Rigollet. Critical attention scaling in long-context transformers. \arx{2510.05554}.
\bibitem{bruno} G. Bruno, S. Chen, Z. Lin, Y. Polyanskiy and P. Rigollet. Scaling Limits of Long-Context Transformers. \arx{2605.08505}.
\bibitem{hayase} T. Hayase and R. Karakida. A model-agnostic scaling rule behind the critical inverse temperature in softmax self-attention. \arx{2605.12697}.
\bibitem{dong} Y. Dong, J.-B. Cordonnier and A. Loukas. \href{https://proceedings.mlr.press/v139/dong21a.html}{Attention is not all you need: pure attention loses rank doubly exponentially with depth}. ICML, 2021.
\end{thebibliography}
\endgroup
\end{document}